\documentclass[11pt,letterpaper]{article}
\usepackage[hmargin=1in,top=.95in,bottom=.81in,headheight=16pt,headsep=17pt,footskip=29pt]{geometry}
\makeatletter
\def\ps@lemma{%
  \def\@oddhead{\vbox{\hbox to\textwidth{\normalfont\small
    \textit{Project Lemma}\enspace\PLnumber\hfil
    \@date\enspace$\cdot$\enspace Version~\PLversion}%
    \vskip4pt\hrule height .35pt}}%
  \def\@oddfoot{\normalfont\small\hfil\thepage\hfil}%
  \let\@evenhead\@oddhead\let\@evenfoot\@oddfoot}
\renewcommand{\maketitle}{%
  \par\begingroup\centering
  {\LARGE\bfseries\@title\par}\vskip10pt
  {\large\@author\par}\endgroup\vskip5pt}
\makeatother
\newcommand{\PLsubjects}[2]{\par\begingroup\small
  \noindent\textbf{Keywords}\quad #1\par
  \noindent\textbf{Mathematics Subject Classification (2020)}\quad #2\par\endgroup}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{plain}
\newcommand{\PLreferences}{%
  \small\let\PLorigbib\thebibliography
  \renewcommand{\thebibliography}[1]{\PLorigbib{##1}%
    \setlength{\itemsep}{1pt}\setlength{\parsep}{0pt}}}
\newcommand{\PLnumber}{040}
\newcommand{\PLversion}{1.0.0}
\ifdefined\XeTeXversion
\newcommand{\tone}[2]{#2}

\DeclareFontFamily{TU}{plcode}{}\DeclareFontShape{TU}{plcode}{m}{n}{<-> "[lmmono10-regular]"}{}

\else
\usepackage{xcolor}
\let\tone\textcolor
\definecolor{sea}{HTML}{185B61}
\definecolor{clay}{HTML}{AA3926}
\fi
\hypersetup{
  pdftitle={The Maximum Order of a Pair Covering with Sixteen Blocks},
  pdfauthor={Troy Valiyaparampil},
  pdfsubject={The exact capacity threshold for covering every pair of points by at most sixteen blocks},
  pdfkeywords={covering designs, pair coverings, fractional matchings, affine plane}}
\newcommand{\tabcap}[2]{\par\smallskip\noindent\refstepcounter{table}\label{#1}{\small\textbf{Table \thetable.} #2\par}\medskip}
\newcommand{\figcap}[2]{\par\smallskip\noindent\refstepcounter{figure}\label{#1}{\small\textbf{Figure \thefigure.} #2\par}\medskip}
\newcommand{\fl}[1]{\left\lfloor #1\right\rfloor}
\newcommand{\cl}[1]{\left\lceil #1\right\rceil}
\newcommand{\pos}[1]{(#1)_+}
\newcommand{\A}{\mathcal A}
\newcommand{\F}{\mathcal F}

\newcommand{\ind}[1]{\mathbf 1_{\{#1\}}}
\newcommand{\code}[1]{\mbox{\texttt{#1}}}
\newcommand{\msk}[1]{\text{\ttfamily #1}}
\title{The Maximum Order of a Pair Covering\\with Sixteen Blocks}
\author{Troy Valiyaparampil\\{\small Independent researcher}}
\date{28 December 2026}
\begin{document}
\maketitle
\begin{abstract}
How many points can sixteen sets of size at most \(k\) cover if each pair must occur together?
For \(k\) at least three, the answer is the integer part of \(31k/9\), less one in twelve residue classes modulo 27,
with a single exception to the subtraction at \(k=13\).
For example, sixteen blocks of size 24 suffice for 81 points but cannot cover 82.
We construct the coverings by varying an extremal fractional matching and using a separate design at 13.
For the upper bound we classify the possible four-element membership sets near the fractional optimum.
A sparse weighting guides the finite proof. Keeping track of sets whose weight drops to zero lets us
return to the original point multiplicities and apply integer bounds.
Lean verifies the resulting criterion for every such capacity.
\end{abstract}
\PLsubjects{covering designs, pair coverings, fractional matchings, affine plane}{05B40, 05C65, 68V15}

\section{The threshold}\label{sec:main}
In a \emph{pair covering} every two distinct points belong together to some block.
Its order is the number of points. Give each of sixteen indexed blocks capacity \(k\),
allowing repetitions and empty blocks.
Define the residue set and ordinary bound by
\[
 R=\{3,7,8,9,12,13,14,18,19,23,24,25\},\qquad
 B(k)=\fl{\frac{31k}{9}}-\ind{k\bmod 27\in R}.
\]
\begin{theorem}\label{thm:main}
For integers \(k\ge3\) and \(v\ge0\), a pair covering of order \(v\) exists
with these capacities if and only if
\begin{equation}\label{eq:max}
 v\le M(k)=B(k)+\ind{k=13}.
\end{equation}
For \(v\ge k\ge3\) this is equivalent to \(C(v,k,2)\le16\).
\end{theorem}

Here \(C(v,k,2)\) is the minimum number of distinct \(k\)-subsets covering all pairs.
For \(v\ge k\) one can enlarge each block to size \(k\) and discard duplicates.
Conversely one can fill unused slots with empty blocks. The indexed question makes sense
even for \(v<k\). At capacities 0 and 1 the largest order is 1, and at capacity 2 it is 6,
by counting pairs.

The first capacities are shown in Table~\ref{tab:initial}. At \(k=24\) the 2011 design of
Jan de Heer and Steve Muir~\cite{ljcr} already covers 81 points with fifteen blocks,
the maximum for fifteen~\cite[Theorem~1]{fifteen}. The sixteenth gives no increase, although
\(\lfloor31\cdot24/9\rfloor=82\). At \(k=13\) it does give an increase, from 43 to 44.
The distinction persists when one asks whether adding 27 places in every block buys 93 new
points. This works for the ordinary construction at every \(k\ge3\), but
\(M(40)=136\), only 92 more than \(M(13)\).

\begin{center}
\begin{minipage}{\linewidth}
\centering
\tabcap{tab:initial}{Maximum orders for one complete set of residues, starting at capacity 3.
The extra point at 13 comes from the design in Table~\ref{tab:44}.}
\small
\begin{tabular}{@{}r|rrrrrrrrrrrrrr@{}}
\(k\)&3&4&5&6&7&8&9&10&11&12&13&14&15&16\\
\(M(k)\)&9&13&17&20&23&26&30&34&37&40&\textbf{44}&47&51&55\\[2pt]\hline
\(k\)&17&18&19&20&21&22&23&24&25&26&27&28&29\\
\(M(k)\)&58&61&64&68&72&75&78&81&85&89&93&96&99
\end{tabular}
\end{minipage}
\end{center}

\paragraph{Related work.}
Label the blocks \(0,\ldots,15\) and replace a point by the set of labels of its blocks.
For \(v\ge2\) these \emph{types} are nonempty and any two meet. Conversely any list
of such types gives a covering, one point per entry. The load on a label is the corresponding
block size. Dividing the multiplicity of each type by \(k\) gives a fractional matching of
mass \(v/k\) in an intersecting hypergraph. This formulation connects the small-block
problem of Mills~\cite{mills} with the data limits of Hall, Horsley and
Stinson~\cite[\S3]{data}.

Koch~\cite[Part~I]{koch} proves that the maximum fractional mass on sixteen labels is
\(31/9\), classifies the extremizers and obtains the exact test for attaining \(31d\)
points at capacity \(9d\). For \(d\ge1\) the covering number there is 16 if \(3\mid d\)
and 17 otherwise. The fractional bound leaves at most one
point to decide once \(B(k)\) is attained. Its equality case alone does not distinguish
81 from 82 at capacity 24. We use Koch's nineteen types in the construction.
The use of prices to discard extensions of a partial family also follows
Koch's method. Our upper proof needs to keep families below equality and
is independent of the fractional classification.

The values \(C(10,3,2)=C(24,7,2)=17\) already appear in
Gordon, Kuperberg and Patashnik~\cite[Table~2]{gkp}, who credit Todorov
for the latter construction. Their 17 for \(C(27,8,2)\) is an upper bound.
At capacity 13 the 2010 de Heer--Muir design in the La Jolla Coverings
Repository~\cite{ljcr} and Koch's bound already give the maximum 44.
The fifteen-block result~\cite[Theorem~1]{fifteen} puts this design at the
minimum number of blocks. For consequences in the other direction, combine
Theorem~\ref{thm:main} with the archived seventeen-block coverings~\cite{ljcr}
on 27 points at capacity 8 and on 84 at capacity 24. The latter replaces each point of
a covering on 21 at capacity 6 by four copies. By restriction,
\[
 C(27,8,2)=17,\qquad C(82,24,2)=C(83,24,2)=C(84,24,2)=17.
\]
No lower bound from these records is needed for the theorem.

\paragraph{Outline.}
The main difficulty is to pass from real weights back to integer multiplicities.
When \(v>3k\), the smallest possible types are four-sets. A bound on the number
of points containing any given four-set already predicts the residue correction.
We show that, above a suitable density, there are only four configurations to check
once seven different four-sets occur. Two come from the affine plane of order three.
The others require separate integer arguments. After elementary reductions,
only the exclusion of 27 points at capacity 8 needs a separate induction. The finite checks below specify what must
be checked on the supplied data and why the checks cover all cases.

\section{Making the coverings}\label{sec:construct}
Group the first twelve labels into classes \(A_i=\{3i,3i+1,3i+2\}\)
for \(0\le i\le3\), and put \(e_i=12+i\). The labels in the classes represent
the twelve lines of the affine plane of order three, grouped by direction.
Use the following types.
\begin{itemize}
\item The nine \emph{pencils}, indexed by \(x,y\in\{0,1,2\}\), are
\[
 P_{xy}=\{x,\,3+y,\,6+[x+y]_3,\,9+[x-y]_3\},
\]
where brackets denote the least nonnegative residue.
\item For \(i=0,1,2\), take \(A_i\) together with either edge of the corresponding
matching on the four exterior labels. In order the matchings are
\(01\mid23,\ 02\mid13,\ 03\mid12\), where \(ij\) stands for \(\{e_i,e_j\}\).
Call the resulting six five-sets \emph{tests}, with the edge through \(e_0\) first.
\item The four \emph{omissions} are \(A_3\cup\{e_j:j\ne i\}\), one for each omitted \(e_i\).
\end{itemize}
These are Koch's nineteen types~\cite[Part~I]{koch}, up to relabelling. Allow six
more types. In either test on \(A_0\), keep its edge and replace \(A_0\) by
\(A_3\cup\{z\}\) with \(z\in A_0\).

Any two distinct pencils meet on their joining line. Every other type contains a
whole class, so it meets every pencil. Tests on different classes meet on an
exterior label, and every edge meets every exterior triple. The six new types
meet one another and the omissions on \(A_3\), a test on \(A_0\) at \(z\),
and the other tests on the exterior. Thus any multiplicities work provided
the loads fit.

\subsection{A period and its initial values}
Koch's equal-parameter choice gives a batch of 93 points. Use five copies of each pencil, six of each test and
three of each omission. Every class label receives \(15+12=27\) points and
every exterior label \(18+9=27\). Write \(k=s+27j\) with \(3\le s\le29\).
Since \(B(k)=B(s)+93j\), it suffices to make the following initial list and
append \(j\) batches.

Write \(4s-B(s)=3a+h\) with \(0\le h<3\). Put
\[
 t=s-3a,\qquad
 n=\begin{cases}1&s=6,\\4&s=7,\\3h&\text{otherwise},\end{cases}
 \qquad d=t-n.
\]
\begin{enumerate}
\item Take \(a\) copies of each pencil. On the classes \(A_0,A_1,A_2\) take
\(t-h+n,t,t\) tests respectively. For a total \(u\), list \(\cl{u/2}\)
copies of the first test followed by \(\fl{u/2}\) of the second.
\item Change the first \(n\) tests on \(A_0\) by the replacement above,
using \(z=[n-i-1]_3\) at index \(i=0,\ldots,n-1\).
\item Let \(L_i\) be the exterior loads so far. Use \(d\) omissions.
For \(i=1,2,3\) omit \(e_i\) exactly \(w_i=\max(0,L_i+d-s)\) times.
Omit \(e_0\) on the remaining \(w_0=d-w_1-w_2-w_3\) occasions.
\end{enumerate}

For instance \(s=7\) gives \(a=1,\ h=2,\ t=n=4,\ d=0\).
The six tests on \(A_0\) use edges \(01,01,01,23,23,23\).
Change the first four, keeping their edges and using \(z=0,2,1,0\) in
that order. Each exterior label then has load 7 and the loads on
\(A_0\) are \(7,6,6\).

The length is \(9a+4t-h=B(s)\). For a short arithmetic check, for each
\(s=3,\ldots,29\) form \(u=(t-h+n,t,t)\), \(b_i=\cl{u_i/2}\),
\(L_0=\sum_{i=0}^2 b_i\) and \(L_{i+1}=b_i+\sum_{0\le j\le2,\ j\ne i}(u_j-b_j)\).
Check
\[
 a,d,t-h\ge0,\qquad \cl{n/3}\le h,\qquad
 \sum_{i=0}^3\max(0,L_i+d-s)\le d.
\]
All 27 checks pass. The last inequality pays for every exterior overload.
Each label of \(A_0\) gets at most \(3a+t-h+\cl{n/3}\), those of
\(A_1,A_2\) get \(3a+t\), and those of \(A_3\) get \(3a+n+d\).

\begin{example}\label{ex:81}
At \(s=24\) we have \(a=5,\ h=n=0,\ t=d=9\). Take five copies of each
pencil, split each test pair \(5+4\), and use nine omissions of \(e_0\).
This gives \(45+27+9=81\) points. The first twelve loads are all 24.
The exterior loads go from \((15,13,13,13)\) to \((15,22,22,22)\).
\end{example}

\subsection{The extra point at 13}
The initial list at 13 has only 43 points. Table~\ref{tab:44} gives the 44-point
covering of Jan de Heer and Steve Muir (2010), transposed from the repository
entry~\cite{ljcr}. Encode a type \(X\) by the hexadecimal expansion of
\(\sum_{i\in X}2^i\), starting with bit zero for the first block.
Each entry gives a type followed by its multiplicity. The multiplicities sum to 44,
each bit occurs 13 times with multiplicity, and the bitwise intersection of
each two types is nonzero.

\begin{center}
\begin{minipage}{\linewidth}
\centering
\tabcap{tab:44}{The separate design at capacity 13, with each hexadecimal type followed by
its multiplicity. La Jolla Coverings Repository v1.2.1, CC BY 4.0.
Block order unchanged.}
\ttfamily
\begin{tabular}{@{}rl@{\qquad}rl@{\qquad}rl@{\qquad}rl@{\qquad}rl@{}}
001F&2&01E1&5&0E22&4&1644&3&6209&4\\
8290&2&A046&1&4850&2&6510&1&9908&5\\
4116&1&3030&2&5082&2&C024&2&A442&2\\
8491&1&6488&1&1415&1&011E&1&2884&2
\end{tabular}
\end{minipage}
\end{center}

Doubling this design gives 88 points at capacity 26. Appending the ordinary
batch of 93 to the 44 points instead fills every block to 40 but misses 687
cross pairs. For instance, \(\msk{001F}\) misses \(\msk{91C0}\) in the batch.
Excluding \emph{every} covering of 137 points at capacity 40 requires the upper bound.

Restriction to any smaller set of points finishes the construction direction of
Theorem~\ref{thm:main}.

\section{Which orders have to be excluded?}\label{sec:reduce}
Fix \(k\ge3\). By restriction it suffices to exclude \(v=M(k)+1\).
Suppose there is a covering. Write \(\A\) for its family of distinct types,
\(w_X\) for their positive integer multiplicities and \(\F\) for its family of
four-sets. Write \(U=\sum_{F\in\F}w_F\). For later use put
\begin{equation}\label{eq:pq}
 a=\fl{\frac{4k-v}{3}},\qquad
 P=5v-15k-12a,\qquad Q=4v-13k-4a.
\end{equation}
Every type \(X\) meets the type of every point, so \(v\le |X|k\). Here \(3k<v\le4k\),
and counting incidences gives
\begin{equation}\label{eq:cap}
 U\ge5v-16k,\qquad
 \sum_{X\supseteq F}w_X\le a\quad(F\in\F).
\end{equation}
Indeed a point whose type contains \(F\) uses at least three places beyond its
first contact with \(F\). The same bound holds for any four-set meeting all types,
even if it is absent. We will need the bound for \emph{all} supersets together.

\paragraph{The arithmetic cut.}
Write \(4k-v=3a+h\), \(0\le h<3\). Then
\[
 P=9v-31k+4h,\qquad 3Q=P+7v-24k.
\]
The ordinary value \(B(k)\) is the last \(v\) with \(P\le0\).
To check this, substitute \(B(k)\) and \(B(k)+1\) for \(3\le k\le29\).
The shift \((k,v)\mapsto(k+27,v+93)\) adds five to \(a\) and preserves
\(P\), and \(P\) increases strictly with \(v\). Thus \(P>0\) at our target,
also when \(k=13\).

If \(7v\le24k\), then
\(k\le7(31k-9v)\le49\), since \(31k-9v<4h\le8\).
Substitution for \(3\le k\le49\) gives the complete lists
\begin{align*}
 7v=24k:\quad &(k,v)=(7,24),(14,48),(35,120),\\
 7v<24k:\quad &(k,v)=(3,10),(8,27),(12,41),(19,65),(24,82),(40,137).
\end{align*}
For \(7v\ge24k\) we have \(P,Q>0\) and at least seven different four-sets.
Indeed, with at most six, \eqref{eq:cap} yields \(5v-16k\le6a\le8k-2v\).
This forces equality throughout, so \(a=4k/21\), impossible for the three
capacities on the equality line. The qualification about these capacities matters.
At the attainable \(k=21,v=72\) there is no arithmetic contradiction.

\begin{center}
\begin{minipage}{\linewidth}
\centering
\tabcap{tab:edges}{The three orders just below \(24k/7\) requiring the structural argument.
In each row \(5v-16k>6a\). The density \(41/12\) is attained in the middle row.}
\begin{tabular}{@{}rr|rrr|rrr@{}}
\(k\)&\(v\)&\(a\)&\(P\)&\(Q\)&\(5v-16k\)&\(6a\)&\(12v-41k\)\\\hline
19&65 &3&4&1&21&18&1\\
24&82 &4&2&0&26&24&0\\
40&137&7&1&0&45&42&4
\end{tabular}
\end{minipage}
\end{center}

For \(k=3,v=10\) each point needs at least five blocks to meet nine partners,
requiring 50 places in 48. Doubling each point of a covering on 41 points
at capacity 12 would give 82 at capacity 24, since the two copies also
meet. We treat \(k=8,v=27\) in Section~\ref{sec:small}. It remains to exclude \(7v\ge24k,\ P,Q>0\) and the three rows of Table~\ref{tab:edges},
always with \(12v\ge41k\) and \(|\F|\ge7\).

\section{Four configurations at density 41/12}\label{sec:forms}
We separate the real-weight argument from the integer restrictions. For a set \(X\)
of labels write \(p(X)=\sum_{i\in X}p_i\) when the labels have nonnegative
\emph{prices} \(p_i\). If the loads are at most \(b\), the total charge to all
types, with multiplicity or weight, is at most \(b\sum_i p_i\).
This simple comparison will serve both purposes.

\begin{lemma}\label{lem:forms}
Let \(\A\) be an intersecting family of nonempty subsets of sixteen labels,
with at least seven distinct four-sets. Suppose nonnegative real weights on \(\A\)
have sum at least \(41/12\) and every label has load at most one. After a
permutation of the labels the family of \emph{all} four-sets of \(\A\),
including those of weight zero, has one of the following forms.
\begin{enumerate}
\item It contains the eight pencils \(P_{xy}\) other than \(P_{00}\).
\item It consists of the seven pencils other than \(P_{00},P_{01}\).
\item It consists of the three rows of the array below with 0 adjoined,
the three columns with 7 adjoined, and the centre \(\{0,7,11,12\}\).
\[
 \begin{matrix}1&2&3\\4&5&6\\8&9&10\end{matrix}
\]
\item It consists of four vertex sets and three diagonals, respectively
\begin{align*}
 &\{0,1,2,3\},\quad\{0,4,5,6\},\quad\{1,5,8,11\},\quad\{2,4,8,12\},\\
 &\{0,7,8,9\},\qquad\{1,4,7,10\},\qquad\{2,5,9,10\}.
\end{align*}
\end{enumerate}
\end{lemma}

Only the first alternative allows further four-sets. In applying the lemma to
Section~\ref{sec:reduce}, use weights \(w_X/k\). After the lemma, permute
the original types with their original integer multiplicities. No rounding of
the weights in the next argument is involved.

\subsection{Reducing the number of positive weights}\label{sec:sparse}
We use the support bound of F\"uredi, as stated by Hall, Horsley and
Stinson~\cite[Lemma~3.2]{data}. Here is the argument with the ambient family
\(\A\) kept fixed. If more than sixteen types have positive weight, their
incidence vectors are dependent. Take a nonzero dependence on this support,
orient it to have nonnegative coefficient sum, and add a multiple to the
weights until the first positive weight becomes zero. There is a negative
coefficient since the vectors are nonzero and nonnegative. This move preserves
all loads and does not lower the mass. Repeat, then scale the weights to have
total 123. The new loads are at most \(123/(41/12)=36\).
Denote these weights by \(u_X\).

For every \(X\in\A\) of size \(s\) we have
\[
 123+(s-1)u_X\le36s.
\]
Hence \(s\ge4\) even for discarded types, and a four-set has weight at most
seven. Let \(t\) count the positive four-sets, \(W\) their total weight,
\(H=123-W\), and \(J=\sum_{|X|\ge5}(|X|-5)u_X\).

Counting all incidences gives \(5\cdot123-W+J\le16\cdot36\).
Also \((9-s)u_X\le57\) for \(s\ge5\), by substitution at \(5,6,7,8\).
There are at most \(16-t\) positive larger types, so
\[
 W\ge39+J,\qquad 4H\le57(16-t)+J,\qquad 5W\ge57t-381.
\]
In particular \(t\ge6\).

\paragraph{Choosing the first six.}
Take the positive four-sets in decreasing order of weight, with arbitrary
tie breaking. For the first \(j\) write \(S_j\) for their weight sum and
\(x_j\) for their minimum. If \(t\le10\), then \(S_6+4x_6\ge W\ge39\).
If \(t\ge11\), then
\[
 S_{11}\ge(57t-381)/5-7(t-11)\ge246/5.
\]
Now \(S_6+5x_6\ge S_{11}\) and \(x_6\le7\), so again \(S_6+4x_6\ge39\).
Shortening the list cannot decrease the left side when the deleted weights
are replaced by the new minimum. Thus
\begin{equation}\label{eq:first}
 S_j+(10-j)x_j\ge39,\qquad 1\le j\le6.
\end{equation}
We use the same finite list of possibilities for the first six in both ranges.

\subsection{A test on a partial list}\label{sec:initial}
For an initial segment \(D\) of length \(j\), form the symmetric matrix
\(L_{XY}=|X\cap Y|-1\) on \(D\). Every entry is nonnegative. On the labels
of \(X\), all types together use at most 144 places and each unit of weight
uses at least one. Subtracting 123 gives
\(\sum_{Y\in D}L_{XY}u_Y\le21\) for each \(X\in D\).
To exclude \(D\) it suffices to give nonnegative integers \(y_X\) and an
integer \(d>0\) such that, with \(c=Ly\),
\begin{equation}\label{eq:cut}
 c_Y\ge d,\qquad \sum_{Y\in D}c_Y\ge10d,\qquad
 840\sum_{X\in D}y_X<1560d .
\end{equation}
Indeed
\[
 21\sum_X y_X\ge\sum_Y c_Yu_Y
 \ge d S_j+x_j\sum_Y(c_Y-d)\ge39d,
\]
contrary to the last test, written with a common factor 40.

\begin{example}\label{ex:cut}
In decimal bit codes, take \(D=(6528,5760,11008,33216,52224,61440)\).
The vector \((16,0,0,0,3,3)\) gives columns \((48,16,16,16,12,12)\).
For \(d=12\) their sum is exactly \(10d\), while \(18480<18720\).
Moving the new set 6528 to the end without moving its coefficient would
invalidate the test.
\end{example}

\paragraph{Exhaustion up to relabelling.}
Start with the empty list. For each stored list try every one of the
\(\binom{16}4=1820\) four-sets. Ignore a repeated set or one disjoint from
a listed set. For each remaining \(X\), prepend \(X\) to the stored list.
Check either \eqref{eq:cut} in this order, or a bijection on the sixteen labels
taking the enlarged family onto a stored family one level deeper.
It is enough to check one addition per orbit under permutations preserving the
old family, provided the permutations covering the other additions are checked.
The numbers of stored lists at lengths zero through six are
\[
 1,\quad 1,\quad 3,\quad 11,\quad 36,\quad 182,\quad 1225.
\]
A permutation transports the full current weighting. Only the set of the
heaviest \(j\) members matters, so their internal order need not be preserved.
Induction therefore puts the first six of any example at one of the 1225
addresses. Neither a unique representative nor a unique route to it is required.

\section{Completing the finite classification}\label{sec:search}
Continue the proof of Lemma~\ref{lem:forms} from each six-set address.
We give the verification rules here. They use only intersections, permutations
and integer comparisons. The lists of coefficients and choices of branches
are supplied with the proof, as indexed in Table~\ref{tab:guide}.
One can check a bound over possible types by running through codes \(0\)
to \(65535\), selecting by size and intersections. In particular, accepting a
price never requires trusting the method by which it was found.

\subsection{Eliminating eleven or more positive four-sets}
Suppose \(t\ge11\). Continue adding the heaviest remaining four-set,
keeping the choice of the first eleven fixed through every relabelling.
At a list \(D\) of length \(6\le j\le11\), we have
\(S_j+(11-j)x_j\ge246/5\). A price with base \(b\ge0\) and gain \(g\ge0\)
closes the list if
\begin{equation}\label{eq:high}
\begin{aligned}
 p(X)&\ge b &&(|X|\ge4,\ X\text{ meets every member of }D),\\
 p(Y)&\ge b+g &&(Y\in D),\qquad \sum_{Y\in D}p(Y)\ge jb+11g,\\
 1440\sum_i p_i&<4920b+1968g.
\end{aligned}
\end{equation}
The base collects \(123b\). The gain on \(D\) collects at least
\(g S_j+(11-j)g x_j\). The last test says these charges together exceed
\(36\sum_i p_i\). A short form of this certificate uses
\eqref{eq:cut} with \(11d\) in place of \(10d\) and \(1968d\) in place of
\(1560d\). Set \(b=\sum_Yy_Y,\ g=d,\ p_i=\sum_{Y\ni i}y_Y\).
Then \(\sum_i p_i=4b\) and \(p(Y)=b+c_Y\) on \(D\).

Of the 1225 addresses, 983 have the short certificate immediately.
For the remaining 242 use Table~\ref{tab:high}. At a branch, try every fresh
four-set meeting the list as in Section~\ref{sec:initial}. Each addition
gives the short certificate on the longer list or a checked permutation to a
list at the next level. Price nodes use \eqref{eq:high}. Since there is no branch
at eleven, induction backwards eliminates this entire range.

\begin{center}
\begin{minipage}{\linewidth}
\centering
\tabcap{tab:high}{Continuation of the 242 lists. The columns count stored lists,
so several additions may lead to the same entry.}
\begin{tabular}{@{}l|rrrrrr|r@{}}
Length&6&7&8&9&10&11&Total\\\hline
Price&192&382&540&266&126&28&1534\\
Branch&50&52&26&11&3&0&142
\end{tabular}
\end{minipage}
\end{center}

\subsection{Restoring four-sets of zero weight}\label{sec:pad}
We now have \(6\le t\le10\). Let \(F\) consist of the first six four-sets
and \(x=x_6\). Form a subfamily \(\mathcal P\) of \(\A\) by taking all
positive types and adding four-sets of weight zero until the number of
four-sets is \(\min(10,|\F|)\). This step is the reason we can use a proof
with only four further places. If we force exactly seven four-sets in
\(\mathcal P\), we have found every four-set of \(\A\). If we find eight
specified pencils, inclusion in \(\A\) already suffices.

Write \(z_+=\max(0,z)\). Choose integer prices, an integer target \(d>0\)
and a surcharge \(\ell\ge0\). We rule out \(\mathcal P\) by verifying
\begin{equation}\label{eq:low}
\begin{aligned}
 180\sum_i p_i+420\ell&<615d,\\
 p(Y)&\ge d &&(Y\in F),\\
 p(X)+\ell&\ge d &&(X\in\mathcal P,\ |X|\ge5),\\
 \sum_{Y\in F}(p(Y)-d)&\ge
 \sum_{\substack{X\in\mathcal P\setminus F\\ |X|=4}}\pos{d-p(X)}.
\end{aligned}
\end{equation}
For the last line, each surplus on the left is multiplied by weight at least
\(x\), each deficit on the right by at most \(x\). Thus the price plus the
surcharge collects at least \(123d\) and at most \(36\sum p_i+84\ell\)
since \(H\le84\), a contradiction.

\paragraph{Paying for unknown sets.}
At a node require \(F\), a set \(G\) of further four-sets and a set of larger
types, and keep a list of excluded types. An exclusion concerns the exact
type, never its proper supersets. A candidate must meet every requirement
and avoid the exclusions. Test the third line of \eqref{eq:low} on every
candidate of size at least five, including the required ones. Count the
deficits on \(G\) explicitly. There are at most \(r=4-|G|\) further
four-sets. Give \(0\le c\le d\) and a list \(E\) such that every candidate
four-set outside \(F\cup G\) and off the list costs at least \(c\).
Bound the remaining deficits by
\begin{equation}\label{eq:reserve}
 r(d-c)+\sum_{X\in E}\pos{c-p(X)}.
\end{equation}
This pays once for each \emph{distinct} type. Its multiplicity has already
been accounted for by the comparison with \(x\).

\begin{example}\label{ex:price}
At address 1, in decimal, \(F=(4896,5264,9536,18816,36352,61440)\).
Require 33041 and 33160 as well. Take \(d=28,\ell=3,c=25,\ E=\varnothing\)
with label prices
\[
 (3,0,0,6,4,3,3,10,12,6,7,6,7,6,6,9).
\]
Their sum is 88, so \(17100<17220\) in \eqref{eq:low}.
The six charges are \(28,28,28,34,28,28\) and the two extra charges are
28 and 37. Testing all types meeting the eight sets gives a lower bound of 25
both on the remaining fours and on the larger types. The surplus 6 pays for
two unknown deficits of at most 3 each. Hence, with 33041 required,
33160 can be excluded. Exchanging labels 2 and 3 preserves \(F\) and
33041 and excludes 33156 as well.
\end{example}

\subsection{Checking the branches}\label{sec:branch}
At the start only \(F\) is required. At each node the claim is universal
over intersecting families with these requirements that evade the four
conclusions and admit the proposed weighting. Every exclusion must be
valid for that whole class. Check the following instructions in order.
\begin{enumerate}
\item \emph{Require a type.} For an additional candidate, enter a child
requiring it, subject to the four-set limit. Inherit the exclusions. Close
the child before excluding the type at the parent.
\item \emph{Exclude a group.} With \(r\ge1\), list at least two fresh
four-sets outside \(F\cup G\), each meeting all requirements and avoiding
the exclusions. If one occurs, every candidate in the family must meet
the union of the list. Reserve one place for a cheapest listed set \(Y\),
pay its deficit, omit it from the residual test and use \eqref{eq:reserve}
with \(r-1\) places. If \(Y\) is absent, set aside any listed member that
occurs. Its deficit is no larger. A successful price excludes the whole list.
\item \emph{Use a permutation.} Preserve each of \(F,G\) and the required
larger family setwise. Transport already proved exclusions at this node by
that permutation. To see why earlier exclusions need not be fixed, pull
a putative counterexample back by the permutation. It has the same
requirements, so every earlier universal exclusion holds on the pullback.
Only previously established sources may be used in a simultaneous step.
\item \emph{Close by price.} Check \eqref{eq:low} with the bound
\eqref{eq:reserve} on the remaining places.
\item \emph{Close by shape.} Check a permutation taking \(F\cup G\) to the
eight pencils or to a listed six- or seven-set family. At six or seven
test all remaining four-sets to rule out another candidate. Six with no
seventh contradicts the padding rule. At seven the image must be one
of the last three families of Lemma~\ref{lem:forms}.
\end{enumerate}
These rules give an induction on the finite trees. In particular a suspended
parent cannot use the exclusion it is trying to prove inside its child.
The data use 1225 trees in 1505 pieces. The end state of each piece must equal
the starting state of the next, including every suspended node. There are
5806 child entries, 1523 groups, 8015 permutation steps, 7021 price closures
and ten shape closures. The last two counts sum to \(1225+5806\).
All trees close, proving Lemma~\ref{lem:forms}.\hfill\(\square\)

\section{The affine cases}\label{sec:pencils}
Return to the original types with their positive integer multiplicities.
We retain the notation of \eqref{eq:pq}--\eqref{eq:cap} and the labelling in
Section~\ref{sec:construct}. In this section a \emph{test} may use any
class \(A_i\) and any exterior edge.

The three matchings on the exterior labels partition the six edges. Call a
matching \emph{doubled} when both edges occur in tests. Then every test on
either edge uses the same class, its \emph{owner}. Indeed, tests with
disjoint edges and different classes would be disjoint. A class can own
more than one matching. For each matching that is not doubled select its
used edge, choosing either if unused. A selected edge need not occur.

\subsection{Eight pencils}\label{sec:eight}
\begin{lemma}\label{lem:eight}
If \(12v\ge41k\) and the eight pencils other than \(P_{00}\) occur, then
\(5v\le15k+12a\).
\end{lemma}
\begin{proof}
View a type as a choice of lines and exterior labels. Its lines must cover
the eight specified affine points. This takes at least three lines, and a
choice of just three must be a whole parallel class. Two nonparallel lines cover five points and a third adds at most two.

Put \(c=4k-v\). At least \(4v-12k\) points of the covering use just three
lines, by summing the twelve line loads. Suppose a four-set contains a
parallel class. Among the points using three lines, those using this class
each make at least two excess contacts with the four-set, hence number at
most \(c/2\). All others must use its fourth label. This gives
\(4v-12k\le c/2+k\), contrary to \(3v>10k\). Thus every four-set consists
of four lines without a full parallel class.

Four such lines covering all nine points form a pencil. Two parallel lines
would leave a third parallel that the remaining two cannot cover. With all
directions different the six pair intersections cost at least five repeated
incidences unless the four lines concur, leaving at most seven points in
the nonconcurrent case. In particular a four-set missing \(P_{00}\) uses
at most three directions.

\paragraph{A price allowing repeated owners.}
Let \(r\) be the number of distinct owners and \(e\) the number of selected
edges, so \(r+e\le3\). For a type \(X\) let \(u,t\) count its lines and exterior
labels. Let \(b\) count lines in owned classes and \(z\) count incidences of
its exterior labels with selected edges. Price \(X\) at
\begin{equation}\label{eq:affprice}
 (30-8r)u+2b+\bigl(6+3(3-r-e)\bigr)t+6z.
\end{equation}
These are label prices with sum \(420-102r\). The term \(3-r-e\) counts
doubled matchings beyond the first for each owner.

Every type with \(t\le1\) has \(b\ge r\), since it must meet the two tests
of every owner. Thus a four-set pays at least \(120-30r\). For \(r=3\)
a four-set missing \(P_{00}\) pays two more, as its at most three directions
must include all three owned classes.

Every larger type pays at least \(126-30r\). For \(u\ge4,\ t\le1\) use
\(b\ge r\) and \(u+t\ge5\). For \(u\ge4,\ t\ge2\) even the base charges
give \(132-32r\). For \(u=3\) there are at least two exterior labels and
\(z\ge e\). Indeed three exterior labels meet every edge, and a test
cannot use the complement of a selected edge. At \(t=2\) the test either
uses an owned class, giving \(b=3\), or contains a selected edge, giving
\(z\ge e+1\). Substitution in \eqref{eq:affprice} proves the bound.

Let \(N\) count, with multiplicity, the four-sets missing \(P_{00}\).
Summing gives
\begin{equation}\label{eq:affsum}
 (126-30r)v+2N\ind{r=3}\le(420-102r)k+6U .
\end{equation}
If \(P_{00}\) occurs, all fours are pencils, so \(U\le9a\). If it is absent,
each four meeting it is one of the eight pencils. A four missing it makes
twelve contacts on the eight, three per line, hence four excess contacts.
Each of the eight pencils makes three excess contacts on itself. Thus
\begin{equation}\label{eq:miss}
 3U+N\le8c,\qquad U-N\le8a,\qquad U\le2c+2a.
\end{equation}
This holds even if \(P_{00}\) is absent but every type meets it.

\paragraph{Finishing the comparison.}
For \(r\le2\), \eqref{eq:affsum} and \(5v\ge17k\) give \(11v\le36k+U\).
If \(U\le9a\), then \(12a\ge4(11v-36k)/3\ge5v-15k\) by \(29v\ge99k\).
With the absent-pencil bound \(U\le2c+2a\), we get
\(12a\ge6(13v-44k)\ge5v-15k\) by \(73v\ge249k\).
Both comparisons follow from \(12v\ge41k\).

For \(r=3\) with \(P_{00}\) absent, \eqref{eq:affsum} and \eqref{eq:miss}
give
\[
 18v\le57k+3U-N\le57k+4c+12a.
\]
Since \(17v\ge58k\) this again implies \(5v\le15k+12a\).

Finally suppose \(r=3\) and all nine pencils occur. Charge two per line of
the unowned class and three per other label, for a sum of 45.
Every type pays at least 15 or contains a pencil and pays at least 11.
To see this, six labels already cost at least 15 and every four is a pencil.
Consider a five-set costing less than 15.
\begin{itemize}
\item Three lines would make it a test, necessarily on an owned class,
costing 15.
\item Four lines must meet the three owners and use the unowned direction.
These four lines cover the plane and form a pencil.
\item Five lines must meet the three owned directions and, to cost less
than 15, use the fourth. One direction occurs twice. The other three
lines meet its missing parallel in distinct points.
Their three pair intersections therefore lie on the two present parallels.
Two intersections lie on one parallel and coincide, since they share a
transverse line. The three transverse lines and that parallel form a pencil.
\end{itemize}
By \eqref{eq:cap} the sum over the nine pencils of the multiplicities of
their supersets is at most \(9a\). Allowing a deficit of four for each
containment gives \(15v\le45k+36a\), as required.
\end{proof}

\subsection{Exactly seven pencils}\label{sec:seven}
The second case of Lemma~\ref{lem:forms} has the seven pencils with
\(P_{00},P_{01}\) removed. We describe the whole finite price test. Use
the order
\[
 P_{02},P_{10},P_{11},P_{12},P_{20},P_{21},P_{22}
\]
for the seven pencils \(R_i\). The missing affine points lie on a line of
class \(A_0\).

\paragraph{Permitted and required tests.}
Order the matchings as \(03\mid12,\ 02\mid13,\ 01\mid23\).
For each matching use a digit \(0,\ldots,3\) to specify an owner if
doubled. Both tests on that class are required, and no other test on that
matching is allowed. Otherwise use 4 or 5 to allow only the first or only
the second edge, respectively, on any class. This gives \(6^3\) choices.
Up to relabelling they are covered by the list
\begin{equation}\label{eq:codes}
\begin{gathered}
544,\ 444,\ 044,\ 144,\ 004,\ 014,\ 114,\ 124,\\
000,\ 001,\ 011,\ 012,\ 111,\ 112,\ 122,\ 123 .
\end{gathered}
\end{equation}
For a direct check, for each triple try all 24 exterior permutations and
all six permutations of \(A_1,A_2,A_3\), fixing \(A_0\) setwise. Compare
both the required and the permitted sets of tests with \eqref{eq:codes}.
The six class permutations are induced by
\((x,y)\mapsto(\pm x,y+bx)\) over the field of order three and preserve
the seven pencils.

\paragraph{Charging supersets.}
Use sixteen label prices \(p_i\) and seven nonnegative surcharges \(h_i\).
With \(S=\sum p_i,\ T=\sum h_i\) the charge
\[
 f(X)=p(X)+\sum_{i:R_i\subseteq X}h_i
 \quad\text{satisfies}\quad \sum_{X\in\A}w_X f(X)\le Sk+Ta
\]
by \eqref{eq:cap}. Check \(f(X)\ge d>0\) on the seven pencils and all
sets of size at least five meeting the required types and avoiding exactly
the forbidden tests. In case 124 use two prices. For the first also require
\(X\) to meet the set of decimal code 15872, for the second its complement
49663. One test applies to the whole family, since a member missing the
first set forces every member to meet its complement.

The seventeen price records satisfy
\begin{equation}\label{eq:seven}
 dv\le Sk+Ta,\qquad 21S+4T\le72d,\qquad
 21S<72d,\qquad 40S+7T<137d .
\end{equation}
For example the first record at 124 has \(d=75\) and
\begin{align*}
 p&=(15,14,22,20,16,18,16,20,18,15,21,15,12,12,9,9),\\
 h&=(3,0,12,12,0,0,0).
\end{align*}
Here \(40S+7T=10269<10275\). Rounding up to 8 gives 10296 and loses the bound.

All records therefore rule out \(k=40,v=137\).
If \(7v\ge24k\), then \(a\le4k/21\). The first two comparisons in
\eqref{eq:seven} force equality throughout. The third gives \(T>0\), so
\(21a=4k\). None of the target capacities on the equality line is divisible
by 21.

\paragraph{The two smaller targets.}
For \(k=19,v=65\) and \(k=24,v=82\) multiply the weights by \(24/k\).
The total is at least 82 and each load is at most 24. The weight containing
each pencil is at most four, since \(a\) is 3 and 4 respectively.
Each required type still has weight at least one.

Start with the seven pencils and the required doubled tests.
For code 544 the allowed exterior edges form the triangle \(01,02,12\).
If some class has no test, we may take it to be class 0 or 1 and forbid
its three tests. Otherwise choose one test per class. Number the
triangle edges \(0,1,2\) as listed. Permuting the triangle vertices and
the last three classes reduces the \(3^4\) choices to
\[
 0000,\quad0001,\quad0011,\quad0012,\quad0111,\quad0112.
\]
These chosen tests are required. Other permitted tests may still occur.
This gives eight trees for 544 and one for each other code.

Each fork asks whether a specified type occurs. Absence forbids just that
type, presence adds it to the requirements. At a leaf, let \(J\) be the set
of required types. Check the minimum charge \(d\) as above with all
the extra requirements and exclusions. Reserve one unit of weight for each
member of \(J\) before charging the balance. Necessarily
\[
 82d+\sum_{X\in J} f(X)\le24S+4T+|J|d.
\]
Each leaf price gives the strict reverse inequality. The 23 trees have
169 forks and 192 leaves. A mere requirement to meet a set would not
justify any reservation for its presence. This finishes the seven-pencil case.

\section{The grid and equality in its bound}\label{sec:grid}
Consider case 3 of Lemma~\ref{lem:forms}. The six \emph{spokes} are the
rows with hub 0 and the columns with hub 7. The centre consists of the two
hubs and the ends 11 and 12. Labels 13, 14 and 15 are called tags.

\begin{lemma}\label{lem:grid}
For this configuration and \(12v\ge41k\),
\[
 4v\le13k+4a.
\]
Equality requires \(k=16s,\ v=55s\) for an integer \(s\).
\end{lemma}
\begin{proof}
Give the hubs, cells, ends and tags prices \(12,8,9,3\) respectively,
of total 123. The spokes cost 36 and the centre 42.
Every other type has size at least five. A type missing a hub has to meet
all three corresponding strips of cells. It also meets the centre, so it
pays at least \(5\cdot3+3\cdot5+6=36\). With both hubs the only type
below 36 is the \emph{connector} \(\{0,7,13,14,15\}\), of cost 33.
This type occurs, since otherwise the positive centre would give
\(123k>36v\), impossible even at \(12v=41k\).

Change the four prices to \(9,7,9,6\), totalling 117.
Add six for each point of spoke type. All types now pay at least 36.
Indeed a larger type with just one central label needs at least three cells,
and two central labels already contribute 18. By \eqref{eq:cap},
\[
 36v\le117k+36a.
\]
Equality fills every label and gives \(a\) copies of every spoke, ruling out
strict supersets of spokes. All other charges must be exactly 36.
A five-set with two central labels and three tags has to contain both hubs
to meet all spokes. Apart from the seven fours and the connector, each
type therefore has just one central label, three cells and one tag.
We call these occurrences \emph{triples}, carrying their central label
and tag along. Disjoint cell triples must share a central label or a tag.

\paragraph{Counting in equality.}
Each cell occurs in \(m=k-2a\) triples, giving \(3m\) triples in all.
As tags are full and the connector uses all three equally, each tag occurs
on \(m\) triples and the connector has \(2a\) copies. The centre then has
\(v-8a-3m=k/4-a\) copies. Each hub occurs on
\[
 h=4k-v-3a\in\{0,1,2\}\quad\text{triples},\qquad 4h=3k-16a,
\]
and each end on \(3m/2-h\). A triple without the row hub visits every
row exactly once. Since each row gets \(3m\) visits, the row-hub triples
collectively make \(h\) visits to each row. Similarly each column receives \(h\) visits from the column hub.

We show \(h=0\). Suppose \(h>0\). Since \(4\mid k\) and \(16a\le3k\),
we have \(m\ge5k/8\ge5/2\), so \(2h\le4<3m\). Each central label thus
belongs to strictly fewer than \(3m/2\) triples.

\paragraph{Why a row or column must be doubled.}
A \emph{diagonal} is any choice of three cells meeting every row and column.
The six diagonals split into two parallel classes of three, the permutations
of each sign. Members of a class are pairwise disjoint, and each diagonal
meets each of the other class once.

No three parallel diagonals can each carry at least \(m/2\) triples.
Otherwise take occurrences on two of them with different central labels.
Such a choice exists since one central label cannot carry the three lines.
The pair shares a tag. Every occurrence on the third diagonal must have
that tag, being disjoint from both and differing in central label from at
least one. Take one such occurrence and the member of the pair with a
different central label. They force that tag on another entire diagonal.
Two whole diagonals and a further occurrence exceed the tag count \(m\).
If all triples were diagonal, the two multiplicities at each crossing
would add to \(m\). Hence within each class all multiplicities would be
equal and one class would have all three at least \(m/2\), impossible.

\paragraph{The missing cell.}
Take a nondiagonal triple \(X\), interchanging rows and columns if needed.
It uses the row hub, hits each column once and doubles a row \(R\).
It cannot fill \(R\), since that would contain a spoke.
Write \(z(X)\) for the missing cell of \(R\).
The singleton of \(X\) outside \(R\) lies in the column of \(z(X)\).
Every diagonal through \(z(X)\) misses \(X\).
The two visits to \(R\) force \(h=2\) (Figure~\ref{fig:hole}). The other row-hub triple avoids
\(R\), so is also nondiagonal.

\begin{figure}[ht]
\centering
\setlength{\unitlength}{1pt}
\begin{picture}(384,101)
\put(26,87){\makebox(112,11){\small Row hub}}
\put(244,87){\makebox(112,11){\small Column hub}}
\put(28,4){\line(0,1){75}}
\put(28,4){\line(1,0){108}}
\put(64,4){\line(0,1){75}}
\put(28,29){\line(1,0){108}}
\put(100,4){\line(0,1){75}}
\put(28,54){\line(1,0){108}}
\put(136,4){\line(0,1){75}}
\put(28,79){\line(1,0){108}}
\put(30,69){\makebox(7,8){\scriptsize 1}}
\put(28,56){\makebox(36,16){\tone{sea}{\(X\)}}}
\put(66,69){\makebox(7,8){\scriptsize 2}}
\put(64,56){\makebox(36,16){\tone{sea}{\(X\)}}}
\put(102,69){\makebox(7,8){\scriptsize 3}}
\put(100,56){\makebox(36,16){\tone{clay}{\(\circ\)}}}
\put(30,44){\makebox(7,8){\scriptsize 4}}
\put(66,44){\makebox(7,8){\scriptsize 5}}
\put(102,44){\makebox(7,8){\scriptsize 6}}
\put(100,29){\makebox(36,16){\tone{sea}{\(X,X'\)}}}
\put(30,19){\makebox(7,8){\scriptsize 8}}
\put(28,6){\makebox(36,16){\tone{sea}{\(X'\)}}}
\put(66,19){\makebox(7,8){\scriptsize 9}}
\put(64,6){\makebox(36,16){\tone{sea}{\(X'\)}}}
\put(102,19){\makebox(7,8){\scriptsize 10}}
\put(100,6){\makebox(36,16){\tone{clay}{\(\circ\)}}}
\put(246,4){\line(0,1){75}}
\put(246,4){\line(1,0){108}}
\put(282,4){\line(0,1){75}}
\put(246,29){\line(1,0){108}}
\put(318,4){\line(0,1){75}}
\put(246,54){\line(1,0){108}}
\put(354,4){\line(0,1){75}}
\put(246,79){\line(1,0){108}}
\put(248,69){\makebox(7,8){\scriptsize 1}}
\put(246,56){\makebox(36,16){\tone{clay}{\(\circ\)}}}
\put(284,69){\makebox(7,8){\scriptsize 2}}
\put(282,56){\makebox(36,16){\tone{clay}{\(\circ\)}}}
\put(320,69){\makebox(7,8){\scriptsize 3}}
\put(318,54){\makebox(36,16){\tone{sea}{\(Z,Z'\)}}}
\put(248,44){\makebox(7,8){\scriptsize 4}}
\put(246,31){\makebox(36,16){\tone{sea}{\(Z\)}}}
\put(284,44){\makebox(7,8){\scriptsize 5}}
\put(282,31){\makebox(36,16){\tone{sea}{\(Z'\)}}}
\put(320,44){\makebox(7,8){\scriptsize 6}}
\put(248,19){\makebox(7,8){\scriptsize 8}}
\put(246,6){\makebox(36,16){\tone{sea}{\(Z\)}}}
\put(284,19){\makebox(7,8){\scriptsize 9}}
\put(282,6){\makebox(36,16){\tone{sea}{\(Z'\)}}}
\put(320,19){\makebox(7,8){\scriptsize 10}}
\end{picture}
\figcap{fig:hole}{A local example of the missing-cell argument. Letters mark visits.
A circle marks the missing cell of a doubled strip. Here
\(X=\{1,2,6\}\) misses 3 in its doubled row. Both column-hub triples
have singleton 3. Their missing cells 1 and 2 lie in the first row, whereas
\(X\) has singleton 6.}
\end{figure}

A diagonal through \(z(X)\) has to share the tag of \(X\).
There are \(m\) visits to \(z(X)\) but \(X\) uses one of the \(m\) tag
positions elsewhere. Thus some nondiagonal visitor uses the column hub.
As with the row hub, its mate is nondiagonal too.

Among the four hub triples two, say \(X,Y\), share a tag. Reorient so that
\(X\) uses the row hub. Count the \(m\) visitors to \(z(X)\), then count
\(X,Y\) once more. Every visitor uses the shared tag or the column hub.
If \(Y\) is a visitor it uses both, so the double count is legitimate.
Consequently
\[
 m+2\le m+\#\{\text{column-hub visits to }z(X)\}.
\]
Both column-hub triples must visit \(z(X)\). Each visits it as its singleton,
since the column doubled by either is avoided by its mate. The same conclusion
holds with \(X,Y\) exchanged.

If \(X,Y\) use the same hub, their missing cells are the same singleton of
a triple on the other hub. They would double the same strip, impossible.
If they use opposite hubs, the singleton of \(Y\) is \(z(X)\). Thus
\(z(Y)\) lies in the doubled row of \(X\), yet must be the singleton of
\(X\) outside that row. This proves \(h=0\). Now \(3k=16a\), giving
the stated dimensions.
\end{proof}

In the main range and at \(k=19,v=65\) we have \(Q>0\). For 82 points at
capacity 24 and 137 at capacity 40 the bound would be tight, but neither
capacity is divisible by 16. This is why the equality argument is needed.

\section{The tetrahedral configuration}\label{sec:tetra}
In case 4 of Lemma~\ref{lem:forms}, regard the first four sets as vertices
of a tetrahedron. Each has a private label, respectively \(3,6,11,12\).
The six pair intersections give the edge labels. The remaining three
four-sets are diagonals. Each contains a pair of opposite edges and two
of the three midpoints \(7,9,10\). The edge pairs and corresponding
\emph{missing} midpoints are
\[
 (0,8)\mapsto10,\qquad (1,4)\mapsto9,\qquad(2,5)\mapsto7 .
\]
Again \(13,14,15\) are tags.

Give edges and midpoints price 8, private labels price 5 and tags price 2.
The sum is 98. A type of size \(s\ge5\) with counts \(e,b,l,t\) of edges,
midpoints, private labels and tags meets the four vertices and three
diagonals, so
\[
 2e+l\ge4,\qquad e+2b\ge3,\qquad 2(e+b)+l\ge6.
\]
For the last inequality use the first if \(b\ge1\), and the second otherwise.
The cost is \(2s+3(2(e+b)+l)\ge28\). Vertices cost 29 and diagonals 32.
Writing \(Z\) for the total weight of diagonals, we have \(Z\ge U-4a\), so
\begin{equation}\label{eq:tetra}
 98k\ge28v+U+3Z\ge28v+4U-12a\ge48v-64k-12a.
\end{equation}
Using \(3a\le4k-v\) gives \(26v\le89k\), impossible for \(7v\ge24k\)
or for \(k=40,v=137\). At \(k=19,v=65\) use the actual floor \(a=3\) in
\eqref{eq:tetra}, which would require \(3120\le3114\).

\paragraph{Equality at capacity 24.}
For \(k=24,v=82\), equality in \eqref{eq:tetra} forces \(U=26,\ Z=10\).
Every larger type costs exactly 28, hence has size five. Solving
\(2(e+b)+l=6\) under the two contact conditions leaves just
\[
 (e,b,l,t)=(1,1,2,1),\quad(3,0,0,2),\quad(2,1,0,2).
\]
Choose a diagonal \(D\) of weight at most three. Call its two edges
together with its missing midpoint \(m\) the \emph{stem}.
In the first two patterns each diagonal is hit exactly once.
In the first, if the type meets the stem it contains \(m\).
Indeed when its edge belongs to \(D\), the midpoint has to meet both
other diagonals. In the third pattern the edges cover all four vertices,
so they are opposite. The midpoint must meet both remaining diagonals.
Thus a type hitting \(D\) twice consists of the stem and two tags.

Let \(M\) be the set of tags omitted by at least one such double hit,
and put \(c=|M|\). A one-tag five-set using a tag of \(M\) must meet
the corresponding double hit on the stem, and therefore contains \(m\).
Use \(g=4\) if \(c=0\) and \(g=2\) otherwise. Give label \(i\) the price
\[
 g\ind{i\notin D}+\ind{i=m}+c\ind{i\text{ is a tag}}-\ind{i\in M}.
\]
These prices are nonnegative and sum to \(12g+1+2c\).
A five-set hitting \(D\) once pays at least \(4g+c\). For one tag the
midpoint makes up any discount, and two tags lose at most \(c\) between
them. A double hit omits one of the \(c\) marked tags, so has \(g=2\)
and pays at least \(3g+1+2c-(c-1)=4g+c\).

Vertices cost \(3g\), the other diagonals \(3g+1\), and \(D\) zero.
There are 56 five-set points, 16 vertex points and at least seven points
on the other diagonals. Consequently
\[
 56(4g+c)+16(3g)+7(3g+1)\le24(12g+1+2c).
\]
The left side exceeds the right by \(5g+8c-17\), respectively \(3,1,9,17\)
for \(c=0,1,2,3\). This contradiction finishes the fourth configuration.

\section{The remaining order at capacity eight}\label{sec:small}
We finish by excluding 27 points at capacity 8. The density \(27/8\) is
below \(41/12\), so Lemma~\ref{lem:forms} cannot be applied.
Instead, we give an induction on a list of small configurations of points.
Its conclusion is independent of the fractional argument.

Enlarge every block to size eight, retaining its label. Every point belongs
to at least four blocks, since three blocks would supply at most 21 of its
26 partners. A point is \emph{low} if it belongs to exactly four blocks
and \emph{high} otherwise. Let \(d\) be the maximum number of low points in
a block. Labels count separately even if the corresponding blocks coincide.

\paragraph{What a record forbids.}
A record specifies a set \(F\) of distinct types. A realization chooses one
point of each specified type. Other copies stay among the unchosen points.
There are two kinds of records.
\begin{itemize}
\item In a \emph{star}, block 0 attains the maximum. All chosen points are
low and lie in block 0.
\item An \emph{ordinary record} specifies the actual \(d\in\{0,\ldots,8\}\).
If any chosen point is high, the chosen points must include all low points.
\end{itemize}
We prove in list order that no record has a realization. The final record
is the empty star, which would be realized just by moving a maximizing
block to label 0.

\paragraph{Local tests.}
With \(h=27-|F|>0\) points unchosen let
\[
 r_i=8-|\{Y\in F:i\in Y\}|,\qquad
 r(X)=\sum_{i\in X} r_i,\qquad s=\sum_i r_i .
\]
Every unchosen type \(X\) satisfies
\begin{equation}\label{eq:contact}
 1\le|X\cap Y|\le r(Y)-(h-1)\quad(Y\in F).
\end{equation}
Indeed \(r(Y)\) counts contacts with the unchosen points, each of the
other \(h-1\) contributing at least one. For a chosen low \(Y\),
\(r(Y)\le32-4-(|F|-1)=h+2\), so the upper bound in \eqref{eq:contact}
is at most three. No such low can repeat. A high type already present
must still be tested for other points.
An unchosen low satisfies \(r(X)\ge h+3\), counting its four contacts
with itself.
For an ordinary record an additional low is possible only when the chosen
points are all low. It must avoid each block already containing \(d\)
chosen lows.

Each ordinary record gives nonnegative prices \(q_i\) and constants \(c,u\)
with
\begin{equation}\label{eq:residual}
 \sum_i q_i r_i<cs+uh.
\end{equation}
Hence some unchosen point satisfies \(q(X)<c|X|+u\), by summing over the
actual points. Call such a type cheap.

\paragraph{Generating all obligations.}
Enumerate subsets of the sixteen labels, using \eqref{eq:contact} and
the low tests just stated. Check the following alternatives.
\begin{enumerate}
\item For a star include each eligible low through 0, and a closure symbol
for the case that these chosen points exhaust the low points through 0.
In the latter case \(d=|F|\).
\item For a direct terminal, test all eligible lows and all highs of
sizes 5 through 16. None is cheap, contradicting \eqref{eq:residual}.
\item For an ordinary branching record include all eligible lows,
regardless of cost. If no low remains, \eqref{eq:residual} forces a cheap
high. Include every cheap high satisfying the contact tests and
\[
 |X|\le s-5(h-1).
\]
Indeed the other unchosen points are now all high. This size restriction
would be unjustified at a direct terminal.
\end{enumerate}

\begin{example}
Record 2 has \(d=2\) and types \(\{0,1,2,3\},\{0,1,2,4\},\{3,4,5,6\}\).
No one label meets all three types, so each of 24 unchosen points needs at
least two of labels 0 through 6. Only \(7\cdot8-12=44\) places remain
there. This is a direct terminal with \(q_i=2\) on those seven labels,
zero elsewhere, \(c=0,\ u=4\).
\end{example}

\paragraph{Checking a link.}
For every obligation outside a direct terminal the data give an earlier
record with types \(D\) and a permutation \(\pi\) of all labels. Check
\[
 D\subseteq\pi(F\cup\{X\}),
\]
adjoining nothing for the closure symbol. A star extension must go to a
star and fix 0. A star closure goes to an ordinary record with \(d=|F|\).
All other links stay ordinary and preserve \(d\).
If \(D\) contains a high, the extension must add a high and the number of
chosen lows must be preserved. Thus the target retains all lows whenever
needed. This is the reason for giving lows priority in the branching rule.
The target may forget high points. For instance the link from record 2219
to 2186 interchanges labels 3 and 4, sending \(\msk{8017}\) to
\(\msk{800F}\) in hexadecimal. It retains seven lows and that high,
dropping nine other high points.

Any realization forces one of the listed alternatives. A link would
realize its target on the very same points with the blocks relabelled,
contrary to induction. The certificate has 87 stars, 1382 direct terminals
and 1143 ordinary branching records, numbered in one list from 0 to 2611.
All 22\,762 links go to earlier records. At the empty star the obligations
are closure and the \(\binom{15}{3}=455\) four-sets through 0.
This excludes the padded covering and therefore the original one.

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:main}]
Section~\ref{sec:construct} gives existence. At one point above the stated
maximum, Section~\ref{sec:reduce} reduces nonexistence to the last induction
and the four cases of Lemma~\ref{lem:forms}. The eight-pencil case contradicts
\(P>0\) by Lemma~\ref{lem:eight}. Section~\ref{sec:seven} excludes the
seven-pencil case. Lemma~\ref{lem:grid} and Section~\ref{sec:tetra} exclude the
remaining configurations, including the equality cases. Restriction and
the full-block conversion in Section~\ref{sec:main} finish the proof.
\end{proof}

\clearpage
\section*{Concluding remarks}
At capacity 24 the grid would have to attain equality in a bound on the
total charge. The visits to a missing cell prevent this even though the
total charge alone permits equality. At capacity 40 one must also keep
the exact floor on the weight containing a four-set. These are two ways
in which a single point can be lost below the fractional optimum.

Together with the fifteen-block maximum \(V_{15}(k)\) of~\cite{fifteen},
the result identifies the whole interval where exactly sixteen blocks are
necessary and sufficient. For \(v\ge k\ge3\) it is
\(V_{15}(k)<v\le M(k)\), possibly empty. For example, the construction
in~\cite{band} gave sixteen blocks for \(1161\le v\le1180\) at capacity
344. The present endpoint is \(M(344)=1184\), so the full interval is
\(1161\le v\le1184\). For orders above \(M(k)\) the theorem gives a lower
bound on the number of blocks. An upper bound there needs a separate
construction.

\section*{Verification}
The source archive includes the Lean~4.36.0 proof and the finite data.
The file \code{C16Sharp.lean} contains both equivalences in
Theorem~\ref{thm:main}. The indexed version is \code{Capacity16.threshold}.
The distinct full-block version, with \(k\le v\), is \code{Capacity16.design}.
The proof includes the initial constructions, the real-weight argument
of Lemma~\ref{lem:forms}, the integer comparisons and the exclusion at
\(k=8\). The historical comparisons and the cited seventeen-block
constructions are separate. Table~\ref{tab:guide} locates the data used
in each finite step.

\begin{center}
\begin{minipage}{\linewidth}
\centering
\tabcap{tab:guide}{Where to check the finite proof. Names refer to files under
\code{formal} with suffix \code{.lean}. A star here denotes a file prefix.
All set codes use bit \(i\) for label \(i\).}
\small
\begin{tabular}{@{}ll@{}}
Step & Data and checks\\\hline
Construction and arithmetic & \code{C16Data}, \code{C16Lower}, \code{C16Sizes}\\
Initial segments & \code{APG*}, \code{APMain}, \code{PJBookSix}\\
At least eleven & \code{HSHeads}, \code{AHBook*}, \code{AHPart*}, \code{HCClose}\\
At most ten & \code{Route}, \code{ALD*}, \code{ALMain}, \code{RFResult}\\
Affine cases & \code{EPCase}, \code{SLData}, \code{PSData}, \code{PTRoots}\\
Grid and tetrahedron & \code{GLResult}, \code{TetraExit}, \code{IXFinal}\\
Order 27 at capacity 8 & \code{EightTable}, \code{EightB*}, \code{EightNeed}, \code{EightJoin}, \code{EightNo}
\end{tabular}
\end{minipage}
\end{center}

For instance, \code{ALD0001} starts with the two entries and the price
of Example~\ref{ex:price}. Test it by summing the label prices on each
candidate. The formal checks often do this in parallel as bits of an
integer. The proofs connect those bits to membership and cost comparisons
on individual sets.

In \code{EightTable} the first field is 9 for a star, \(d\) for an ordinary
branch and \(10+d\) for a direct terminal. Files \code{EightB0000} through
\code{EightB2592} check consecutive groups of up to 32 records.
Read a link from the low end in hexadecimal. Four digits give the added
type (zero for closure), the next sixteen the images of labels 0 through 15
in that order. The rest is a zero-based index into this group's preceding
records in reverse order followed by the supplied list of earlier records.

The data for the seventeen seven-pencil prices are in \code{PSData}.
A record gives \(d\), the sixteen label prices in increasing label order
and the seven surcharges in the pencil order of Section~\ref{sec:seven}.
In the two-target trees an internal node gives the set code, then the absence
branch, then the presence branch.

\clearpage
\paragraph{Reproducing the checks.}
Start in \code{problems/040-sixteen-block-maxima} in the source archive.
The audit compares the independent statements in \code{Statement.lean}
with the proofs in \code{C16Sharp.lean} and permits only the axioms
\code{propext}, \code{Classical.choice} and \code{Quot.sound}.
With Python 3.11 or later, check the individual points and residue classes
as follows.
\begin{quote}
\small\ttfamily
python3 -I -B verification/physical.py\\
python3 -I -B verification/residues.py
\end{quote}
For the proof, follow the pinned setup and preflight in
\code{formal/README.md}. From \code{formal}, replace \code{FRESH} below by a
new directory outside the problem and its dependencies. In a POSIX shell
the full check of the 531 proof modules runs with
\begin{quote}
\small\ttfamily
lake env python3 -I -B -X utf8 -u replay.py --output FRESH
\end{quote}
A successful run prints \code{PASS sixteen-block replay} and the digest of
\code{receipt.json}.
The paper and source archive are available at
\def\releaseurl{https://github.com/troytsv/project-lemma/releases/tag/sixteen-block-maxima-v1.0.0}
\par\smallskip\noindent{\ttfamily\footnotesize\href{\releaseurl}{\releaseurl}\par}

The data in Table~\ref{tab:44} are used under
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.
The table groups equal membership sets of the original points.

\paragraph{Contributions.}
Troy Valiyaparampil directed the research and set the verification standards.
OpenAI Codex developed the proofs, wrote the Lean formalization and checking
programs, ran the checks and drafted the manuscript. Gemini Neon reviewed
the mathematics and presentation of an earlier version.

\begingroup\raggedright
\PLreferences
\bibliographystyle{plain}
\bibliography{references}

@article{gkp,
  author={Gordon, Daniel M. and Kuperberg, Greg and Patashnik, Oren},
  title={New constructions for covering designs},
  journal={J. Combin. Designs},volume={3},pages={269--284},
  note={\href{https://arxiv.org/abs/math/9502238v1}{arXiv:math/9502238v1}},
  year={1995}
}

@misc{ljcr,
  author={Gordon, Daniel M.},
  title={The {La Jolla} {Coverings} {Repository}},
  howpublished={Version 1.2.1, Zenodo, \href{https://doi.org/10.5281/zenodo.24119701}{doi:10.5281/zenodo.24119701}},
  year={2026}
}

@misc{data,
  author={Hall, Joanne and Horsley, Daniel and Stinson, Douglas R.},
  title={Bounds on data limits for all-to-all comparison from combinatorial designs},
  howpublished={\href{https://arxiv.org/abs/2309.00213v1}{arXiv:2309.00213v1}},
  year={2023}
}

@article{mills,
  author={Mills, W. H.},
  title={Covering designs {I}: Coverings by a small number of subsets},
  journal={Ars Combinatoria},
  volume={8},pages={199--315},year={1979}
}

@misc{koch,
  author={Koch, Jack},
  title={Five first {Mills} numbers and a divisibility obstruction for pair coverings},
  howpublished={\href{https://hexagonmath.org/2612.08755v1}{hexagonmath.org/2612.08755v1}},
  year={2026}
}

@misc{band,
  author={Valiyaparampil, Troy},
  title={Pair coverings with fifteen blocks and the equality case on fifteen labels},
  howpublished={\href{https://github.com/troytsv/project-lemma/releases/tag/fifteen-block-coverings-v1.0.4}{Project Lemma 022, version 1.0.4}},
  year={2026}
}

@misc{fifteen,
  author={Valiyaparampil, Troy},
  title={The maximum order of a pair covering with fifteen blocks},
  howpublished={\href{https://github.com/troytsv/project-lemma/releases/tag/fifteen-block-maxima-v1.0.1}{Project Lemma 031, version 1.0.1}},
  year={2026}
}
\endgroup
\end{document}